%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\reg}{\operatorname{reg}}
\newcommand{\depth}{\operatorname{depth}}
\newcommand{\N}{\mathbb{N}}
\title{Prescribed positive regularity gaps for monomial ideals with depth-one fiber cones}
\author{Zackary Loevseth}
\date{26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For every field and every positive integer $r$, we construct a six-generated equigenerated primary monomial ideal in two variables whose fiber cone has depth one and whose Rees algebra has regularity exactly $r$ greater than its fiber cone. In particular this gives a counterexample to Dawn--Saloni's Conjecture 9.1 (A), which predicts equality when the fiber cone is not Cohen--Macaulay. The construction uses a previously studied four-exponent seed, a coprime product introducing explicit holes in its fiber, and a congruence ensuring a highest-degree adjacent split in the Rees algebra. An example in degree 1244 has regularities 33 and 34. The general argument is symbolic, supplemented during development by separate automated exact checks of finite instances.
\end{abstract}
\section{Setting and result}
Let $k$ be any field, $d\ge1$, and $\{0,d\}\subseteq S\subseteq\{0,\ldots,d\}$. Set
\[
I=(x^sy^{d-s}:s\in S)\subseteq k[x,y],\quad
R=\bigoplus_{n\ge0} I^nt^n,\qquad F=R/(x,y)R.
\]
The grading is by $n$, with coefficient variables of degree zero. Regularity is
\[\reg B=\max_i(\operatorname{end} H^i_{B_+}(B)+i),\]
where the end of the zero module is $-\infty$. Depth of $F$ is at its homogeneous maximal ideal. Dawn and Saloni \cite{ds}, Conjecture 9.1 (A), ask whether $\reg R=\reg F$ when the fiber cone of such an equigenerated $(x,y)$-primary monomial ideal fails to be Cohen--Macaulay. We exhibit examples with exactly six minimal generators and therefore in the scope of their conjecture.
\begin{theorem}
For every field $k$ and integer $r\ge1$, there exists such an ideal with exactly six minimal generators, $\depth F=1$ and $\reg R-\reg F=r$.
In particular, the exponent set
\[
d=1244,\qquad S=\{0,311,380,933,1064,1244\}
\]
has $\depth F=1$, $\reg F=33$ and $\reg R=34$.
\end{theorem}
Unrestricted counterexamples were already known, including those of Trung \cite{trung} (Proposition 3.3 and Remark 3.4) and Dawn--Saloni. The unrestricted all-gap problem B is distinct, and Bijwe \cite{bijwe}, Sections 1--2, claims its solution using Cohen--Macaulay fibers. Our proposed contribution is the simultaneous depth-one condition and prescribed positive gap. We reproduce the relevant local cohomology and known seed calculations below so the final construction can be read independently. No priority or minimality of support or degree is asserted.
\input{proof}
\input{example}
\section{Relation to prior work}
The four-generator seed in Section 4 is already covered in full by Chaudhary--Khandelwal \cite{ck}, Theorem 4.1 and Proposition 4.2. In their parametrization substitute
\[
(\ell_1,\ell_2,w_1,w_2,u,v)=(K+p,q,p,p,m,0).
\]
Both lengths are at least two, $p$ is smaller than both, $1\le m\le K=\ell_1-w_2$, and $0\le v\le J=\ell_2-w_1$. Their determinant is $(K+p)q-p^2=a$, and the exponents $\alpha=mp$, $\beta=mq$ have $0<\alpha<\beta<a$ and primitive gcd. Swapping counting coordinates gives the two rectangles in Section 4. Their Proposition 4.2 and (4.5) give the regularity parameter $L$ and conductor-sum defect $p(\beta-\alpha)=mpJ$; subtracting two gives the Frobenius-sum formula. The degree-311 seed also fits their Theorem 4.5 with pairwise coprime parameters $(19,9,5)$. Their sumsets regularity invariant is not Rees regularity.
 
Their Theorem 5.1, applied separately to $bA\cup\{a\}$ and $bA\cup\{(b-1)a\}$ for $|A|\ge4$, recovers the individual conductor formulas of the product: deleting the new point leaves gcd $b$, and $b$ copies of the new point sum to one or $b-1$ copies of $ab$, padded with zeros. These two one-point sets give the product's respective semigroups; the one-point construction preserves Cohen--Macaulayness, whereas simultaneous additions here create holes. Their Corollary 3.8, with Dawn--Saloni Corollary 4.3(a), also excludes a four-exponent non-Cohen--Macaulay counterexample; this says nothing here about five generators.
 
Bijwe \cite{bijwe}, Sections 1--2, uses the minimum-coin method, the same cost increments and corner extremizers for an unrestricted gap family. His strict Frobenius hypothesis need not follow for every seed in our Section 4; for example $(p,J,K,m)=(5,1,1,1)$ gives $q=6$, $a=11\le pq-p-q$. The direct subtraction proof needs only $a\in\langle p,q\rangle$. The local cohomology criteria also recover relevant arguments from Dawn--Saloni Sections 3--5, while their Section 8 gives a coin-count method. Thus we do not claim novelty for the auxiliary family, unrestricted gap theorem, local cohomology characterization or elementary normal forms. Prior search records and independent source checks were bounded; research priority remains unestablished.
\section*{Computational checks and AI assistance}
The symbolic proof and the explicit degree-1244 example are presented in the manuscript. During development, a separate automated mathematical audit checked the symbolic argument and reconstructed the example by two finite methods, as described in Section 6. The finite checks are corroborative, not the basis of the universal quantifier. Their code, raw outputs and internal review records are not included with this manuscript. No proof-assistant certification or human peer review is claimed.

AI assistance contributed to mathematical development, automated model-based verification and manuscript preparation.
\end{document}

%% file: proof.tex
\section{Degrees detected by intervals}
For a primitive exponent set ($\gcd S=1$), write $\Sigma=\langle S\rangle$, $\Theta=\langle d-S\rangle$, $D_n=\Sigma\cap(nd-\Theta)$ and $nS$ for the exact $n$-fold sumset, allowing repetitions and padding by zeros ($0S=\{0\}$). Let $w_i,t_i$ be the least elements of $\Sigma,\Theta$ respectively in residue $i$ modulo $d$. These exist since both semigroups contain $d$ and generate all residues. Put
\[
h_i=(w_i+t_{-i})/d,\qquad H=\max_i h_i.
\]
The part of $D_n$ in residue $i$ is exactly $w_i+ed$ for integers $0\le e\le n-h_i$. The largest gaps over all integers, including negative ones when necessary, are $\phi=\max w_i-d$ and $\theta=\max t_i-d$.

Equigeneration identifies $F$ with the monomial algebra generated by $x^sy^{d-s}t$, $s\in S$: modulo $(x,y)I^n$ precisely the distinct monomials of total polynomial degree $nd$ survive. In both rings the positive-degree ideal is the radical of $(X,Y)$ for $X=x^dt$ and $Y=y^dt$, since each positive generator's $d$th power is a product of $X,Y$, and the degree-zero quotient is reduced. Both rings are domains. Compute local cohomology with the two-element \v{C}ech complex; $H^0=0$.

For a Laurent monomial $x^uy^vt^n$, associate the integer interval $[nd-v,u]$. In $R$ it belongs precisely when $n\ge0$ and this interval meets $nS$. In $R_Y$ it must meet $\Sigma$: multiplication by a large power of $Y$ permits any needed zero padding without changing the interval. Similarly membership in $R_X$ requires intersection with $nd-\Theta$. In $R_{XY}$ the condition is that the interval be nonempty, since multiplication by $X$ translates it by $d$ into the cofinite part of $\Sigma$, and $Y$ permits padding. These tests hold in negative degrees as well, with membership in $R$ then impossible. For $F$ the tests are restricted to singleton intervals. Nothing cancels across distinct exponent triples; each triple occupies at most one dimension in a localization. Hence $H^1$ is computed by simultaneous membership in the two single localizations modulo the ring, and $H^2$ by membership in the double localization modulo their sum.
 
For $n\ge0$, the basis of $H^1(F)_n$ corresponds to holes $D_n\setminus nS$. There are none below zero, since $u$ and $nd-u$ cannot both be nonnegative. For $R$ the corresponding basis is indexed by intervals meeting both $\Sigma$ and $nd-\Theta$ but missing $nS$ in nonnegative degrees. A witness for $n>0$ must lie in $[0,nd]$, since otherwise it would contain one endpoint or miss one semigroup. No such witness exists at zero; negative degrees contribute at most zero to regularity. For either ring, $H^2$ is nonzero in degree $n$ precisely when some integer $u$ is outside $\Sigma$ and $nd-u$ outside $\Theta$. A singleton suffices. In opposite residues the largest possible sum of such gaps is $w_i+t_{-i}-2d$, so $\operatorname{end} H^2=H-2$. The fiber is finite over the polynomial ring $k[X,Y]$ by the generator powers; it has dimension two. It is Cohen--Macaulay exactly when there are no holes and otherwise has depth one.

At $n\ge\reg F$ with $n\ge1$, $D_n=nS$ and each integer lies in at least one of $\Sigma,nd-\Theta$. Indeed the latter coverage holds as soon as $n\ge H-1$. A witnessing interval must then contain adjacent integer points in opposite exclusive sets; call them a split at positive level $n$. The possible gap orders at $u,u+1$ are
\[
\begin{array}{c|cc}
 & \Sigma\text{ gap}&\Theta\text{ gap}\\
\hline
nd-\Theta\text{ only, then }\Sigma\text{ only}&u&nd-u-1\\
\Sigma\text{ only, then }nd-\Theta\text{ only}&u+1&nd-u
\end{array}
\]
and either forces $nd\le\phi+\theta+1$. Conversely at $n\ge1$ and $n\ge H-1$, either pair of gaps in this table (with $[u,u+1]\subseteq[0,nd]$) forces the corresponding split by coverage. Such an interval avoids $D_n$ and therefore $nS$. This positive-level qualifier is needed for the normalized degree-one edge case. We will use only positive levels and nonnegative gaps.

\section{Introducing holes by a coprime product}
Let $A$ have degree $a$, gcd one and a Cohen--Macaulay fiber. Use the preceding notation with degree $a$, and set $L=\max h_i$. Then $nA=D_n(A)$, so $w_i$ is attainable with $h_i$ terms and no fewer: any shorter representation would force an opposite value below $t_{-i}$. In particular $\reg F(A)=L$.

Take $b$ coprime to $a$ and $B\subseteq[0,b]$ of integer exponents containing $0,1,b-1,b$, with at least one omission and $2B=\{0,\ldots,2b\}$. Let $S=bA\cup aB$ of degree $d=ab$; gcd is one. Residues are indexed by pairs $(i,j)$ with $0\le i<a$, $0\le j<b$, using $bi+aj$. The forward minimum and opposite minimum are
\[
W=bw_i+aj,\qquad V=bt_{-i}+a(-j\bmod b),
\]
with the remainder chosen in $[0,b-1]$. Indeed the semigroups are $b\Sigma_A+a\N$ and $b\Theta_A+a\N$, (where \(\N\) includes zero), and the two residues force each part separately to attain at least the indicated minimum. Thus $(W+V)/d=h_i+[j>0]$, where the bracket is an indicator, and $H=L+1$.

If $W+ed\in D_n$, it is attainable with $n$ terms when $j\in B$, using $w_i$, optionally $j$, and $e$ copies of $d$. For omitted $j$ and $e\ge1$, use two $B$-terms for $j+b$ and $e-1$ copies of $d$. For omitted $j$ and $e=0$, two $B$-terms for $j$ suffice if $n\ge h_i+2$. At $n=h_i+1$ this is impossible: any representation partitions into sums $W=bU+aV'$ (assign common endpoints to one part only). The residues force $U\ge w_i$, $V'\ge j$, and hence equality in both. The respective parts require at least $h_i$ and two terms. Therefore the complete hole list is $W$ in level $h_i+1$, for each $i$ and omitted $j$. The last degree is $L+1$ and
\[
\depth F=1,\quad \reg F=L+2,\quad
\phi=b\phi_A+(b-1)a,\quad \theta=b\theta_A+(b-1)a,
\]
where the gap formulas follow by independently maximizing the residue minima and subtracting $ab$.

This also gives a transfer estimate. Suppose a CM seed had degree $a_0$ and gcd $g$, and divide its exponents by $g$ to get degree $a=a_0/g$. The regularities are preserved: for $R$ the faithfully free degree-zero extension $k[x^g,y^g]\subseteq k[x,y]$ (basis $x^iy^j$, $0\le i,j<g$) commutes with the localization calculation, and for $F$ the monomial algebra identification yields graded isomorphism. The proposed output, formed with $b=a_0+1=ga+1$ before normalization, reduces after division by $g$ to $bA\cup aB$ (with $B$ as above). For a positive seed gap $r$ we have $a\ge2$ and a split $z,z+1$ at $n=L+r-1\ge L$ in either order, since $H^2$ contributes only $L$. Set $j=g+1<b$. At level $n+1$ the consecutive points
\[
bz+aj,\qquad b(z+1)+a(j-g)
\]
retain the original exclusive memberships: if $0<s<b$ then $bz+as\in b\Sigma_A+a\N$ iff $z\in\Sigma_A$, by reduction modulo $b$ and $a\in A$. The complement is $b(na-z)+a(b-s)$ and gives the same equivalence for $\Theta_A$. Apply this to $(z,g+1)$ and $(z+1,1)$; their difference is $b-ag=1$. They avoid $D_{n+1}$ even if that level is below the new $\reg F$. Thus $\reg R\ge n+2=L+r+1$ and the new gap is at least $r-1$. The exact positive-gap construction below instead uses $b=4$.
 
\section{A known four-exponent seed}
Take coprime positive integers $p,J$, let $q=p+J$, and choose positive $K,m$ with $m\le K$. Write
\[
a=pJ+qK,\quad \gcd(m,a)=1,\quad
A=\{0,mp,mq,a\},\quad L=q+K-2.
\]
The family and the corner computations are known in the sense discussed in Section 7. Here $0<mp<mq<a$. Let $P=\langle p,q\rangle$. All $N\in P$ have a unique expression $N=pi+qj$ with $0\le i<q$, $j\ge0$. The least coin count is $c(N)=i+j$, as reducing $i$ by $q$ increases $j$ by only $p$. Adding $a$ increases $c$ by $J+K$ when $i<p$, and by $K$ otherwise. Hence $c(N+a)\ge c(N)+m$.
 
The set $Q=P\setminus(a+P)$ has exactly one member per residue modulo $a$ since $a\in P$ and $P$ is cofinite. In residue $mN$ with $N\in Q$, the first semigroup minimum is $mN$. Indeed a representation is $mN'+\ell a$ with $N'=N+sa$, $s\ge0$. The opposite minimum is $c(N)a-mN$: the reflected semigroup consists of $\ell a-mN'$ with $N'\in P$ and $\ell\ge c(N')$; for this residue $N'=N+sa$, and $c(N')\ge c(N)+sm$. The bound is attained at $s=0$. The paired height equals $c(N)$, and $mN$ is attained at that level using its canonical count. Padding by copies of $a$ and zero attains every $D_n(A)$, so the seed is Cohen--Macaulay.

Subtracting $a$ in the canonical coordinates shows that $Q$ consists of two rectangles:
\[
J\le i<q,\ 0\le j<K;\qquad
0\le i<J,\ 0\le j<K+p.
\]
For $i<J$ the negative first coordinate after subtraction is corrected by adding $q$ and subtracting $p$ from the second. Both top corners have $c=L$. Define $N_0=p(q-1)+q(K-1)$ and $N_1=p(J-1)+q(K+p-1)$, with $N_1-N_0=pJ$. The maximum of $mN$ is at $N_1$. Since $a>mq$, $c(N)a-mN$ increases in both coordinates and its maximum is at $N_0$. Therefore
\[
\phi_A=mN_1-a,\quad \theta_A=(L-1)a-mN_0,\quad
\phi_A+\theta_A=(L-2)a+mpJ.
\]
 
\section{Prescribing the gap}
Impose $4mpJ+1=\kappa a$ with $\kappa=4r+7$. This forces $a\equiv3\pmod4$ and $\gcd(m,a)=1$. Use the coprime product of Section 3 with $b=4$, $B=\{0,1,3,4\}$; this has only omission 2 and $2B=\{0,\ldots,8\}$. The result is
\[
S=\{0,4mp,4mq,a,3a,4a\},\qquad d=4a.
\]
The six exponents are distinct, since $0<mp<mq<a$ and $a$ is odd; each generator is minimal because all are of the same degree. The fiber has depth one and regularity $L+2$. The largest gaps satisfy
\[
\phi+\theta+1=4(\phi_A+\theta_A)+6a+1=(L+r+1)d+a.
\]
Let $n=L+r+1\ge L+2=\reg F$. Since $a<d$, no higher level can contribute to $H^1(R)$ by the preceding split bound. At level $n$ take $u=\phi-a=4\phi_A+2a$. This is a gap of $\Sigma$: membership in $4\Sigma_A+a\N$ would force the coefficient of $a$ to be $2+4t$, $t\ge0$, giving $\phi_A\in\Sigma_A$. Also $nd-u-1=\theta$ is a gap of $\Theta$. Both gaps are nonnegative for our parameters, so $[u,u+1]\subseteq[0,nd]$ and coverage gives the first split orientation. It witnesses $H^1(R)$ in degree $n$. As $H^2$ contributes only $H=L+1$, we get $\reg R=n+1=L+r+2$.

To realize the parameters for every $r\ge1$, put $p=\kappa+1$, $J=\kappa+2$. Then $p,J$ are coprime, $q=2\kappa+3$ is odd and coprime to $pJ$, and $\kappa$ is coprime to $4pJ$. Choose any $K\ge\kappa$ satisfying
\[
\kappa(pJ+qK)\equiv1\pmod{4pJ}.
\]
There are solutions in an arithmetic progression because $\kappa q$ is invertible. Set $m=(\kappa a-1)/(4pJ)$, a positive integer. The inequality
\[
3pJ-\kappa q=\kappa^2+6\kappa+6>0
\]
gives $4pJ-\kappa q>pJ$ and hence $4pJ(K-m)=(4pJ-\kappa q)K-\kappa pJ+1>0$ for $K\ge\kappa$. Both seed semigroups omit 1 ($mp>1$ and $a-mq\ge pJ>1$), ensuring the needed positive gaps. This proves the theorem for all $r\ge1$.

%% file: example.tex
\section{Degree 1244 and independent checks}
A much smaller choice for $r=1$ is $p=5$, $J=9$, $q=14$, $K=m=19$, $a=311$, $L=31$. The congruence identity is $4mpJ+1=3421=11a$. Thus
\[
d=1244,\quad S=\{0,311,380,933,1064,1244\},
\quad \phi=27201,\quad \theta=14161.
\]
The missing sum 622 belongs to $D_1\setminus S$. There are precisely two last holes, 24714 and 28134 at level 32. At level 33 the adjacent split $[26890,26891]$ has complementary gaps 26890 and 14161. The monomial $M=x^{26891}y^{14162}t^{33}$ has polynomial degree one above $33d$; it is therefore a Rees-algebra witness and not a fiber monomial. Explicit expansions
\[
\begin{split}
26891&=311+13\cdot380+18\cdot1064+2\cdot1244,\\
14162&=23\cdot180+8\cdot864+2\cdot933+1244
\end{split}
\]
in 34 terms certify $YM$ and $XM$ in $R$ respectively (with residual factors $y$ and $x$), whereas the adjacent pair of gaps proves $M\notin R$. Thus $H^1(R)_{33}\ne0$.
 
As corroboration of the symbolic proof, a separate automated audit during development reconstructed the example using two exact finite methods. The first uses minimum-length integer recurrence $c(0)=0$ and $c(z)=1+\min_{s>0,s\le z}c(z-s)$ for both semigroups, with impossible lengths infinite. Attainment of $d$ consecutive values after each last gap and addition of $d$ certify all further values. The exact sets have 311 holes in total, with final degree 32, and no simultaneous gaps at degree 31 (they occur at degree 30). Coverage propagates with addition of $d$. For $n\ge33$ and $u\in D_{n+1}$, coverage at $n-1$ gives either $nd-u\in\Theta$ or $u-d\in\Sigma$, so $D_{n+1}=D_n\cup(d+D_n)$ and equality with sumsets propagates from degree 33. Therefore $\operatorname{end}H^1(F)=32$, $\operatorname{end}H^2=30$, and $\reg F=33$ with depth one. At level 33 there are two first-orientation splits, above and $[27201,27202]$; $34d=42296>41363=\phi+\theta+1$ excludes higher levels. Hence $\reg R=34$.

The second method computes residue-module corners by direct enumeration of 66,045 multiplicity tuples of the four interior generators (at most 33 factors). Each side's candidate residue minimum is attained, and the edge inequality $w_{i+s}\le w_i+s$ together with $w_0=0$ proves global minimality by induction (also for the reflected side). Saturated bidegrees in residue $i$ are $(w_i+ed,t_{-i}+fd)$ for $e,f\ge0$, with corner degree $h_i\le32$. Minimality precludes endpoint factors in a corner representation. Enumeration finds 933 attained corners and 311 absent corners, with both immediate successors of every absent corner attained; adding endpoint factors fills all remaining points. Thus both methods agree on every hole. The residue maxima bound the two gap orientations by levels 33 and 27, respectively; only the former lies in the high-level coverage range, so 27 is not asserted to be an actual split.
 
The two finite procedures above describe the checks of this example. Their archived programs and raw outputs are not supplied with the manuscript; the universal construction and its regularity calculation are proved symbolically in the preceding sections.